\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,longtable,array,calc,xcolor,hyperref}
\newcommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\definecolor{nav}{RGB}{19,75,91}
\hypersetup{colorlinks=true,urlcolor=nav,linkcolor=black,citecolor=nav,pdfauthor={Jiarui Zhang},pdftitle={Vertex and facet counts under simultaneous Minkowski indecomposability}}
\begin{document}
\begin{center}
{\small\sffamily\color{nav} PREPRINT\qquad JANUARY 2027\par}
\vspace{10pt}
{\LARGE\bfseries\color{nav} Vertex and facet counts under simultaneous\\[3pt]Minkowski indecomposability\par}
\vspace{8pt}
{\large \href{https://orcid.org/0009-0007-3220-6520}{Jiarui Zhang}\par}
\end{center}
\begin{abstract}
We determine which pairs of vertex and facet counts can occur for a polytope and its polar when both are Minkowski indecomposable. In dimension D at least four, with n vertices and at least n facets, the range for n at least D plus three has no gaps. Its upper endpoint is the cyclic bound minus the product of the integer part of D over two and the excess of n over D plus one. A construction using Gale diagrams and a moving vertex near an edge gives rational realizations and controls the rank of the facet relations.
\end{abstract}
\textbf{Background.} Sjöberg and Ziegler {[}SZ{]} studied these projections using the simplicial \(g\)-theorem and localized the unresolved large pairs in odd dimension near the cyclic bound. The indecomposability version is related to a conjecture of Smilansky, counterexamples of Padrol and Poullot {[}PP{]}, and the sharp small-excess results of Pineda-Villavicencio {[}P{]}. The proof below supplies the whole spectrum and makes no large-size assumption. Here indecomposability means that every Minkowski summand is a nonnegative homothetic copy up to translation. We write {[}U{]} for our earlier upper bound argument and include its relevant part here.

\section*{1 The classification}\label{the-classification}

Let \(D\ge4\), \(p=\lfloor D/2\rfloor\), and suppose that \(D+1\le n\le y\). We seek a \(D\)-polytope \(P\) with \(n\) vertices and \(y\) facets. In an application with the two counts reversed, interchange \(P\) and \(P^\circ\). Put \(q=n-D-1\) and write

\[
\begin{aligned}
U_{2p}(n)&=\binom{n-p}p+\binom{n-p-1}{p-1},
&\qquad U_{2p+1}(n)&=2\binom{n-p-1}p,\\
M_D(n)&=U_D(n)-pq,
&\qquad B_D(n)&=1+U_{D-1}(n-1).
\end{aligned}
\]

In each parity \(M_D(n)-B_D(n)=\binom{p+q}p-1-pq\). Call a count \textbf{ordinary} if \(y\le U_D(n)\) and, in odd dimension, \(U_D(n)-y\) is not an odd integer strictly between \(0\) and \(p\).

\textbf{Theorem 1.} The following list is exact. All positive answers have rational realizations.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For \(q=0\), only the simplex occurs.
\item
  For \(q=1\), the unrestricted counts are \(y=l+ab\), where \(a,b\ge2\), \(l\ge0\), \(a+b+l=D+2\). Requiring \(P^\circ\) indecomposable adds exactly the requirement that such a representation exist with \(l\ge1\).
\item
  For \(q\ge2\), unrestricted counts are precisely the ordinary ones. Requiring \(P^\circ\) indecomposable gives exactly \(n\le y\le M_D(n)\).
\end{enumerate}

In \textbf{every} case, including when \(P^\circ\) must be indecomposable, one may require \(P\) indecomposable as well.

The condition in the second item concerns existence of a representation. For example, in dimension six, with eight vertices, a circuit of parts \(3,5\) has fifteen facets, whereas the maximum with indecomposable polar is thirteen.

\textbf{Necessity.} The cyclic bound is McMullen\textquotesingle s. For a simplicial polytope in odd dimension, Dehn--Sommerville gives an even number of facets. For a nonsimplicial polytope the loss from the bound is at least \(p\) as observed in {[}SZ, p. 16{]} and proved again in Section 1.1. Indeed write \(r\) for the dimension of the span of all affine relations on the facets of \(P\), extended by zeros. By {[}U{]},

\[
t(P^\circ)=n-D-r,\qquad y\le U_D(n)-pr,
\tag{1}
\]

where \(t\) is the dimension of the deformation cone modulo translations. Thus \(t(P^\circ)=1\) forces \(r=q\). The \(q=1\) assertion follows from the unique affine dependence. Its zero coefficients give \(l\) pyramid apices and the remaining circuit has a facet for every choice of an omitted vertex from each sign class. Both classes have at least two elements. Conversely take simplices in complementary spaces meeting at a common relative interior point and then take pyramids. A circuit is simplicial and a pyramid and its polar are indecomposable. Simplicial polytopes in dimension at least three with triangular two-faces are indecomposable, by the usual edge argument recalled below. This proves the first two cases.

We will construct a continuous band of counts with prescribed independent relations. Define

\[
\eta_D=\begin{cases}p-2&D=2p,\\0&D=2p+1.\end{cases}
\]

\textbf{Proposition 2.} For \(q\ge2\) every integer

\[
B_D(n)-\eta_D\ \le y\le\ M_D(n)
\tag{2}
\]

is realized by a rational polytope with exactly \(q\) nonsimplex facets, all circuits with independent affine relations. All other facets are simplices. The construction also gives at least one such polytope at \(M_D(n)\) with parts \(p+1,D-p\) in every exceptional facet.

There is no assertion that (2) starts at the least count for this special class. In dimension four and five stronger lower endpoints are available by separate methods. We will give a linear lower endpoint in \(q\) for all dimensions. The high counts between \(M_D(n)\) and \(U_D(n)\) are treated separately in Section 7.

\subsection*{1.1 Proof of the rank bound}\label{proof-of-the-rank-bound}

For completeness we include the facet-count part of {[}U{]} with the filtration indexed by actual rank increments. Put the origin inside \(P\). Write \(Z_i\) for the relation space on the vertices of a facet \(F_i\), extended by zero to all labels. Assignments of scalar values to the vertices of \(P\) that are affine on every facet form the orthogonal complement of \(\sum_i Z_i\). They extend linearly to the cones over the facets, giving the continuous piecewise linear functions on the normal fan of \(P^\circ\). Small perturbations of the support function in either direction by such a function stay convex, since the inequalities off each cone are strict on the remaining rays. The support functions span this space, and each convex member occurs as a summand of a sufficiently large multiple of the original support function. Conversely support functions summing to the original are linear on each cone by convexity. Taking out translations proves the dimension formula in (1), and \(t=1\) is precisely indecomposability.

Use a generic height vector \(w\) to triangulate all facets compatibly by lower hulls, without new vertices. Write \(T\) for the boundary triangulation and \(T_i\) for the ball on \(F_i\). If \(\Gamma\) is such a \((D-1)\)-ball or sphere, let \(I_\Gamma\) be its monomial ideal of nonfaces. Its \(h\)-polynomial is \(\sum_{\sigma\in\Gamma}t^{|\sigma|}(1-t)^{D-|\sigma|}\) including the empty face. We use the standard face ring formula

\[
h_j(\Gamma)=\dim\mathcal{P}_j(\ker A)-\dim(I_\Gamma|_{\ker A})_j,
\]

where \(\mathcal{P}_j\) denotes homogeneous polynomials and \(A\) has the vertex vectors as columns. Indeed the rows give parameters since the vertices of each maximal simplex are linearly independent. The ball and sphere face rings are Cohen--Macaulay, so their reductions by these parameters have this Hilbert series {[}R{]}. The local kernel is \(Z_i\) because the facet lies in a plane at level one. For the global matrix put

\[
\delta_j=\binom{n-D+j-1}j-h_j(T)=\dim(I_T|_{\ker A})_j\ge0.
\]

The binomial is the cyclic \(h_j\) for \(j\le p\).

Order the facets arbitrarily. Put \(W_i=Z_i\cap\sum_{\ell<i} Z_\ell\) and \(d_i=\dim Z_i-\dim W_i\), so \(\sum d_i=r\). On the coordinates of \(F_i\) minimize \(w\cdot u\) over the intersection of a generic strictly positive translate \(a+W_i\) with the nonnegative orthant. The sum of coordinates is fixed, giving compactness. No feasible vector has more than \(\dim W_i\) zero entries by genericity of \(a\). Let \(J_i\) be the positive support of a minimizer. For each \(\ell<i\) the intersection of \(J_i\) with the labels of \(F_\ell\) is a simplex. Otherwise the barycenter of those labels has a strictly lower representation on the lower triangulation of the intersection. The difference of the two representations lies in \(W_i\), and a small transfer from the original support to the lower one improves the minimizer.

The subspace \(E_i\subseteq Z_i\) supported on \(J_i\) has dimension at least \(d_i\). Restriction of polynomials to \(E_i\) induces a surjection on the quotients by the restricted nonface ideals. Hence the image of the local degree \(j\) ideal on \(E_i\) has dimension at least \(\binom{d_i+j-1}j-h_j(T_i)\) for \(j\ge1\). Choose a basis from the nonface monomials supported on \(J_i\). These monomials belong to \(I_T\) and vanish on every earlier \(Z_\ell\) by the simplex property just proved. Restricting successively to \(E_1,E_2,\ldots\) shows independence of all these representatives on the global kernel. Thus

\[
\delta_j+\sum_i h_j(T_i)\ge\sum_i\binom{d_i+j-1}j\ge r\qquad(1\le j\le p).
\]

By Dehn--Sommerville, the loss from the cyclic facet count to that of \(T\) is at least \(\sum_{j=1}^p\delta_j\). Merging \(T_i\) back loses \(\sum_{j=1}^D h_j(T_i)\), all entries nonnegative. Adding proves (1).

\subsection*{1.2 Two elementary tools}\label{two-elementary-tools}

A circuit facet of a \(D\)-polytope has \(D+1\) vertices with a unique relation, up to scale, having no zero coefficients. It has simplicial proper faces. When all nonsimplex facets are circuits, all two-faces are triangles since \(D\ge4\). In a Minkowski decomposition every oriented edge splits into nonnegative multiples along the same edge direction, by exposing its two endpoint vertices and the edge. On a triangle the three factors for one summand agree by closure. Every vertex figure has connected graph, hence all factors at any vertex agree. By connectedness of the whole graph the factor is global, giving the required homothety up to translation. For pyramids, propagation using the triangles on base edges alone suffices.

Independent circuit relations permit simultaneous resolution of any subfamily with either choice of sign. More explicitly choose a height vector with prescribed positive, negative or zero scalar products against the relations. With zero in the interior move each vertex \(v_j\) to \(v_j/(1+\epsilon h_j)\). For small positive \(\epsilon\) each facet is subdivided by its lower height subdivision. In fact if the old facet is \(a\cdot x=1\), a linear form \(b\) agreeing with a lower piece on this facet gives the new inequality \((a+\epsilon b)\cdot x\le1\). All other vertices keep their old strict inequalities. These cones cover the old radial fan. A relation with a positive scalar product yields one simplex per positive coefficient by omitting the corresponding index. A retained relation rescales coordinatewise by \(1+\epsilon h_j\), preserving all signs and independence.

For reference, the Gale rows of a configuration on \(N\) labels form a matrix whose columns span the relations on its homogeneous point vectors. Conversely a spanning list of rational rows in \(\mathbb{R}^q\) is a Gale diagram of \(N\) distinct vertices in dimension \(N-q-1\) if every open linear halfspace contains at least two rows. Indeed after deleting any one row the others still positively span. Rescale positively to make the sum zero and take a rational basis of the column orthogonal complement beginning with the all-ones vector. A proper face corresponds to a complement with a strictly positive dependence, by the supporting slacks. Facets correspond to minimal positive dependences. The open halfspace condition can be checked before rescaling. If a facet complement spans a hyperplane, applying a normal to the rows gives the unique relation on that facet, up to the positive rescalings. A subset of vertices is cofacial, that is, contained in a facet, exactly when the convex hull of its complementary rows contains zero.

We will also use this immediate counting rule in dimension \(D=2p\). Suppose all exceptional facets are independent circuits of type \((p+1,p)\) and every set of at most \(p-1\) vertices is cofacial. If \(h\) sets of size \(p\) are not cofacial, the number of facets is

\[
U_{2p}(n)-pr-h.
\tag{3}
\]

Resolve every exceptional facet into \(p+1\) simplices. Its only minimal nonface on these labels is the positive part of size \(p+1\). Thus every cofacial set of size at most \(p\) survives. In the simplicial \(h\)-vector only the middle entry differs from the cyclic one, by \(-h\), by the triangular \(f\)-to-\(h\) transformation and Dehn--Sommerville. The resolution adds \(p\) per circuit. The odd dimensional version for balanced circuits and no missing sets through \(p\) follows by the same argument.

\section*{2 Two antipodal pairs}\label{two-antipodal-pairs}

We prove Proposition 2 at \(q=2\). Pineda-Villavicencio {[}P, Theorem 1{]} has already realized every integer in \((B,M]\) with the polar indecomposable at this excess. We need the extra counts just below \(B\) and control over the nonsimplex facets.

Begin with \(N=D-1\) nonzero planar Gale rows in distinct directions modulo sign. Add two opposite pairs on different lines, avoiding the old rows. Let \(T\) count positive triples among the original rows. If the two lines split them into \(\ell_i,N-\ell_i\), the number of facets is

\[
T+N+2+\sum_{i=1}^2\ell_i(N-\ell_i).
\tag{4}
\]

In fact the two opposite pairs contribute two, a triple with just one new row is obtained by choosing two old rows separated by its line and taking the unique closing sign, and each old row chooses exactly one pair of signs for a triple using both lines. If \(1\le\ell_i<N\) both sides of each line receive at least two rows after including the other pair. All other lines automatically meet the Gale condition. The sole nonsimplex facets are the two circuits complementary to the pairs. Their relations are independent because they come from normals of different lines.

\subsection*{2.1 A walk for the old rows}\label{a-walk-for-the-old-rows}

For each old row let \(k_i\) be the number of other old rows strictly to its left. Then

\[
T=\binom N3-\sum_i\binom{k_i}2,\qquad
\sum_i k_i=\binom N2 .
\]

Each nonpositive triple is in an open semicircle and has a unique first ray in an arc of length less than \(\pi\) containing the triple. As a directed line rotates once, the number of rows to its left crosses the level edge \([k_i,k_i+1]\) down at row \(i\) and the reflected edge \([N-1-k_i,N-k_i]\) up half a turn later.

Here are explicit walks. In even dimension \(D=2p\) prescribe positive integers \(c_1,\ldots,c_a\) with sum at most \(p-1\). Use \(c_j\) downcrossings on each of the two edges with lower endpoints \(p-1\pm j\). The central edge has \(2p-1-2\sum c_j\) downcrossings. In odd dimension \(D=2p+1\) prescribe positive \(c_0,\ldots,c_a\) summing to \(p\), giving \(c_j\) downcrossings on each of the two edges at \(p-1-j,p+j\).

For either prescription take a half-turn walk from the least occupied level to the largest. Ascend each edge once with extra up-down excursions on it just before the ascent. On a reflected pair of edges of multiplicity \(c_j\) put \(c_j-1\) excursions on the lower one and none on the upper. On a single central edge of odd multiplicity \(b\) put \((b-1)/2\) excursions. Reflect this walk in height to obtain the second half-turn. The first half has \(N\) steps. Place the old row at the crossing for each downward first-half step, and at its opposite for each upward first-half step. Indeed the number of downward steps in the first half is the required initial level, so the resulting walk is exactly the prescribed one. Take the crossing directions rational on an open half-circle. Both additional lines can be chosen in the indicated open chambers, even when the requested levels are equal.

In (4) the cyclic maximum for \(T\) comes from balancing the \(k_i\) about \((N-1)/2\). Substituting these balanced values and the most even splits of each additional line gives \(M_D(D+3)\). Therefore the following deficits from \(M\) are attainable.

\begin{itemize}
\tightlist
\item
  For \(D=2p\), take one split at \(p-1\) and one at \(p-1-u\). Then
\end{itemize}

\[
\delta=\sum_{j=1}^a j^2c_j+u(u+1),\qquad 0\le u\le\min(a,p-2).
\tag{5}
\]

\begin{itemize}
\tightlist
\item
  For \(D=2p+1\) take one split at \(p\) and one at \(p-u\). Then
\end{itemize}

\[
\delta=\sum_{j=0}^a j(j+1)c_j+u^2,\qquad 0\le u\le\min(a+1,p-1).
\tag{6}
\]

The formulas use only the difference in the sum of squares in the triple count. In either case the first circuit has parts \(p+1,D-p\) after the other antipodal pair is included, and the second one does too for \(u=0\).

\subsection*{2.2 Covering the required integers}\label{covering-the-required-integers}

In (5) we need \(0\le\delta\le\binom p2+p-2\). Let \(P_a=1^2+\cdots+a^2\) and take \(a\) maximal with \(P_a\le\delta\). Use one copy of each square. For \(p\ge10\) one has \(P_{p-5}>\binom p2+p-2\) by the value at ten and first differences, so at least five additional squares are available. The remainder is at most \(a^2+2a\). For \(a\ge2\) if necessary use an additional \(a^2\), leaving at most \(a^2\). Lagrange\textquotesingle s four-square theorem then applies with terms bounded by \(a^2\). For \(a=1\) use at most three ones and for \(a=0\) there is nothing to add. Here \(u=0\) suffices.

In (6) we need \(0\le\delta\le\binom p2\). Use \(u=0\) or \(1\) to match the parity and divide the remaining target by two. With \(T_j=j(j+1)/2\) take the largest \(a\) for which \(\sum_{j=0}^a T_j\) fits. For \(p\ge8\), \(\sum_{j=0}^{p-4}2T_j>\binom p2\) by the value at eight and first differences. At least four additional triangular numbers are available. If \(a\ge1\) the remainder is less than \(T_{a+1}\), so using \(T_a\) once if needed reduces it to at most \(T_a\). Use Gauss\textquotesingle s three-triangular-number theorem and fill unused positions with zeros. For \(a=0\) the remainder is zero.

For transparency these are the first missing nonnegative deficits using just the indicated \(u\in\{0,1\}\) (respecting its upper bound) in the small cases. To reproduce the finite check take \(w_j=j^2\) or \(j(j+1)\) respectively and \(E_{a,0}=\{0\}\). Recursively set \(E_{a,i+1}=\{e+w_j:e\in E_{a,i},\,0\le j\le a\}\). At each \(0\le a\le p-1\) add \(\sum_{j=1}^a w_j\) and the permitted line penalties to \(E_{a,p-1-a}\), then take the union.

{
\begin{longtable}[]{@{}lllllllll@{}}
\toprule\noalign{}
\(p\) & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Even & 2 & 6 & 10 & 19 & 28 & 44 & 69 & 115 \\
Odd & 4 & 6 & 12 & 18 & 30 & 68 & 98 & 128 \\
\end{longtable}
}

This proves Proposition 2 for \(q=2\).

\section*{3 Starting configurations with a fixed edge figure}\label{starting-configurations-with-a-fixed-edge-figure}

For Sections 3 and 4 take \(D=2p\), \(k=D-2=2a\) with \(a=p-1\). We use an edge \(AB\). Put \(A=0\), \(B=(0,1)\) in coordinates \((y,s)\in\mathbb{R}^{k+1}\times\mathbb{R}\). Project the tangent cone at \(A\) along \(B\) to a pointed cone \(K\), and take a positive section \(L\) of \(K\). Write the remaining vertices as \((r_i z_i,s_i)\) for \(r_i>0\), \(z_i\in L\). We require the following data, also used in {[}U, Section 4{]}.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The \(z_i\) are distinct vertices of \(L\) in the alternating order \(c,t_1,\ldots,t_m\). This means all ordered maximal minors in the homogeneous section have the same strict sign. Every facet through \(AB\) is the simplex on this edge and a facet of \(L\).
\item
  Facets through \(A\) missing \(B\) have inequalities \(s\ge L_i(y)\). The upper envelope of these linear forms on the section has domains given by the simplices \(c*F\) over the facets \(F\) of \(L\) avoiding \(c\), possibly with one merged cell. A merger uses only \(c,t_1,\ldots,t_{k+1}\). It is absent if \(m=k+1\).
\end{enumerate}

Here and below \(*\) denotes convex hull of the displayed sets. To see the connection with the envelope, a ray to any other vertex has its lower feasible height precisely where a facet through \(A\) missing \(B\) is tight. The inequalities involving \(AB\) describe \(K\). Sectioning the remaining boundary of the tangent cone gives the indicated domains. Facets of an alternating \(k\)-polytope are sets of \(a\) pairs of consecutive labels on the cycle, by the signs of its ordered minors. The ones avoiding \(c\) are disjoint consecutive pairs in the linear list of the \(t_i\).

\textbf{Lemma 3.} Edge data of this form exist with exactly \(q\) independent circuit facets of type \((p+1,p)\) and \(M_{2p}(n)-h\) facets, for each of the following \(h\):

\[
q=2,\quad 0\le h\le p-1,\qquad
q=3,\quad 0\le h\le 2p-4.
\tag{7}
\]

In each example at least one circuit misses \(B\). If \(w\) circuits miss \(B\), the number of facets containing \(B\) is

\[
y_B=U_{2p-1}(n-1)-(p-1)(q-w).
\tag{8}
\]

\textbf{Proof for \(q=2\).} Use ordered planar Gale rows

\[
H_i=(-1)^i(1,i),\quad 0\le i\le2p,\qquad
H_A=-H_{2h},\quad H_B=-H_{2p}.
\]

Among the original rows every open half-plane contains at least \(p\) rows, by a single threshold in the parameter order. The only nonsimplex facets correspond to the two opposite pairs. Each line splits the remaining original rows evenly, and the other new row breaks the tie. The relations are independent. There are exactly \(h\) noncofacial \(p\)-sets. In fact their complements must lie in an open half-plane, which contains at most \(p+1\) old rows and must therefore contain both new rows. To contain \(H_B\) and \(p+1\) old rows it selects an even prefix class and an odd suffix class with a threshold between \(2i\) and \(2i+1\). The row \(H_A\) is selected precisely for \(0\le i<h\). A small change of threshold avoids all ties, and no smaller set can be noncofacial. Now use (3).

Deleting the rows \(A,B\) gives the Gale rows of the homogeneous quotient by \(AB\), up to positive factors. This follows by restricting relations to the surviving labels, since the two removed homogeneous columns are independent. The complementary maximal minors give the alternating order starting at \(c=0\). In particular the quotient lies in a positive chart because its remaining Gale rows positively span. The facets through \(AB\) are simplices. Those through \(A\) missing \(B\) correspond to cofacets \(\{B,i,j\}\) with \(0<i<j<2p\), \(i\) odd and \(j\) even, together with \(\{B,2p\}\). This follows by the alternating signs for a positive triple in slope order. The latter pair merges exactly the cells with \(j=2p\), by deleting each odd label in turn on the projected circuit \(0,\ldots,2p-1\). This verifies both edge conditions.

\textbf{A rank-three diagram.} Put \(b=2p+2\), \(u=b-2\), \(v=b-1\). Use \(b\) old labels \(0,\ldots,v\) and the two labels \(B=b,A\). For \(0\le i\le v\) write

\[
P_i=(1,x_i,x_i^2),\qquad x_0=0,\quad x_1=1,\quad x_i=3^{i-1}\ (i\ge2).
\]

Take \(P_b=P_v+\epsilon(P_v-P_u)\) for a sufficiently small rational \(\epsilon>0\). Put \(H_i=(-1)^iP_i\) including \(i=b\). Ordered triples of the \(P_i\) have positive determinant except for \(u,v,b\), which are collinear. Indeed a triple using \(v,b\) and a label before \(u\) has the sign of that label with \(u,v\) in order. All other new strict signs follow by continuity.

In the line of \(P_0,P_1\) use \(X(t)=(1,t,t)\). Choose

\[
3\le i\le b-3\text{ odd},\qquad i<j\le b\text{ even},
\qquad H_A=X(\tau_{ij}),
\tag{9}
\]

where \(X(\tau_{ij})\) is the intersection with the line of \(P_i,P_j\). All intersections for \(2\le i<j\le b\) occur at \(1<\tau_{ij}<x_i\) and are in lexicographic order of the pairs, except for the common intersection from \(u,v,b\). To see this, for \(j\le v\) one has \(\tau_{ij}=x_ix_j/(x_i+x_j-1)\). It increases with \(j\) and exceeds \(x_i/2\), which separates successive first indices. For \(i<u\), as \(P_b\) goes slightly past \(P_v\) along the last side, the intersection passes strictly beyond \(\tau_{iv}\). This follows from the determinant identity

\[
\det(P_i,P_b,X(\tau_{iv}))=-\epsilon\det(P_i,P_u,X(\tau_{iv}))>0.
\]

The determinant decreases in \(t\) near this zero. The collinear last three use \(\tau_{uv}\). Lines through one of \(0,1\) introduce no further coincidences at (9).

The \(b\) old rows by themselves put at least \(p\) rows in every open linear halfspace. For a generic form its signs on the unsigned parabola have at most two changes. After alternation this gives at least \(p\) of either sign. A form vanishing on one or two old rows can be perturbed to make both negative. The vertex criterion follows. Apart from the triples

\[
\{u,v,b\},\qquad \{A,0,1\},\qquad \{A,i,j\}
\tag{10}
\]

no three rows are dependent. Each indicated triple is positive. For example \(X(t)\) past \(P_1\) is a negative multiple of \(P_0\) plus a positive multiple of \(P_1\), and \(X(\tau_{ij})\) lies before \(P_i\) on the affine line of \(P_i,P_j\). The two planes involving \(A\) intersect in its line, which is not on the plane of \(u,v,b\). Thus the three facet relations are independent. Each circuit has parts \(p,p+1\). For the first plane the initial \(2p\) entries alternate and \(A\) breaks the tie. For the second plane all labels from \(2\) through \(b\) alternate. For the last plane the signs away from \(i,j\) are those of \((-1)^\ell\) up to a common factor, reversed strictly between \(i\) and \(j\). The reversal affects equally many of each sign and the omitted labels have opposite parity.

Deleting \(A,B\) leaves a Gale matrix of alternating type, again by complementary minors. In particular \(c=0\) and the ordered labels \(1,\ldots,v\) give the required figure of \(AB\). A positive quadruple involving \(B\) and three old labels \(l_1<l_2<l_3\) occurs exactly for parities odd, even, odd, excluding \(l_2=u,l_3=v\). This is the cofactor test, since in the strict case the ordered minors of the unsigned columns are positive. These are precisely the complements of the simplices from \(c\) for facets of \(L\) avoiding \(c\), with the last indicated group replaced by the one cell complementary to \(\{u,v,b\}\). The cells in the group delete one odd label from \(0,\ldots,u-1\) and triangulate that projected circuit. This verifies the edge conditions including the location of the merger.

\textbf{Counting the offsets.} First take the last admissible pair in (9), namely \((b-3,b)\). Every \(p\)-set is cofacial. Otherwise by strict separation and generic perturbation some form is positive on at most \(p\) rows. On \(0,\ldots,b\) it must have exactly \(p\) positives after alternation. Before alternation its positive values occur in a block from an odd index \(s\) through the odd index \(t-1\), with \(t\) even. Indeed the variation bound of two still holds including \(P_b\), since the ordered maximal minors are nonnegative and can be made positive by a small displacement of \(P_b\). Equivalently a line cuts the boundary of this convex polygon at most twice in the strict case. The minimum uses a negative initial sign, with the positive block favoring odd indices by one. If \(s=1\), the form is positive on \(X(\lambda)\) for \(\lambda>1\) by its values at \(0,1\). The case \(s=v\) is impossible since \(P_v\) lies between \(P_u\) and \(P_b\) and would be the sole positive member of that triple before alternation. Thus for \(s>1\) we have \(s\le b-3\) and \(\tau_{st}\le\tau_{b-3,b}\). In this case the form is positive at \(X(\tau_{st})\) by extrapolation from \(P_s,P_t\), and remains positive for larger parameters since its value at \(P_0\) is negative. In either case it is positive on \(H_A\), a contradiction. Equation (3) gives \(M\) at this endpoint.

Now move \(H_A=X(\lambda)\) along the line in the interval \(1<\lambda<\tau_{uv}\). This contains all the values in (9) with room on both sides. At the excluded common intersection of the last three labels, further positive dependencies can occur. The permanent pairs of planes in (10) remain. A change of facets can occur only when an additional triple becomes positive, exactly at the pairs in (9). In fact a vanishing triple which has no positive relation cannot make or destroy a minimal positive dependence on four rows. At a positive crossing the neighboring four-row cofacets use that triple and one label on the required side of its limiting plane. This follows by continuity of the two strictly positive coefficients representing \(-H_A\) in the plane and by testing the remaining coefficient normally to the plane. Since \(\det(P_i,P_j,X(\lambda))\) decreases through zero and \(i+j\) is odd, at \(\lambda\) just smaller the closing rows have \(\det(H_i,H_j,H_\ell)>0\). These are the \(p\) odd labels outside the gap, adjusted by the equal exchange inside the gap. Immediately after the crossing the \(p+1\) other labels close. At the crossing itself the single cofacet triple replaces the closing quadruples. Thus between consecutive crossing \emph{values}, the facet number increases by exactly one. There are \(\sum_{l=1}^{p-1}(l+1)=p(p+1)/2-1\) such values. Their deficits run from zero through \(p(p+1)/2-2\), which covers (7).

\textbf{The figure at \(B\).} In both seeds every open halfspace still has at least \(p\) rows when \(B\) is deleted. This gives a \((p-1)\)-neighborly figure at \(B\) on all remaining labels by the face criterion. Its only exceptional facets come from the old circuits containing \(B\). The vertex \(B\) is in the larger class in each, as seen from the signs above. The corresponding figures have balanced classes \(p,p\). The relations remain independent by restriction of the homogeneous dependencies containing \(B\) to the quotient. Resolving these balanced circuits gives a neighborly simplicial \((2p-1)\)-polytope, adding \(p-1\) facets for each circuit. This proves (8). \(\square\)

\section*{4 The edge sweep}\label{the-edge-sweep}

An extremal insertion from {[}U{]} preserves the edge data for reuse. We give the details and vary its last application. In this section \(q\) is the excess \textbf{after} the insertion, so \(n=2p+1+q\) is the new vertex count and \(m=k+q-1\). Use \(q\ge3\). The starting polytope has the edge data of Section 3 and only independent circuits as exceptional facets. Write

\[
F_*=\{u_1,\ldots,u_k\}=\{t_{m-k+1},\ldots,t_m\},\qquad G=A*c*F_* .
\]

Here \(G\) is an unmerged facet, since \(m\ge k+2\).

\textbf{Lemma 4.} A new vertex can be inserted near \(A\), retaining all vertices and exceptional facets, and creating one new independent circuit facet missing \(B\). The increments in the facet count and in the number through \(B\) have the form

\[
I=J+H-r_0,\qquad I_B=H.
\tag{11}
\]

In this section \(r_0\) is a local count, unrelated to the relation rank in (1). The new circuit has parts \(r_0+1,2p-r_0\). Initially \(r_0=p\),

\[
I=U_{2p}(n)-U_{2p}(n-1)-p,\qquad
H=U_{2p-1}(n-1)-U_{2p-1}(n-2).
\tag{12}
\]

This initial insertion preserves the edge data with a new first endpoint. There is also a sequence of available insertions, all from the \emph{same} starting polytope, ending at \((J,H,r_0)=(1,k,1)\). Its successive changes consist of the stages \(j=0,\ldots,p-2\). In stage \(j\) there are

\[
N_j=\binom{p+q-2-j}{p-1-j}
\tag{13}
\]

steps. At each step \(J\) falls by one and \(H\) falls by \(2j\). The value \(r_0\) falls by one on exactly one step of the stage and stays fixed on all others. Thus \(I\) falls by \(2j+1\) except for one fall of \(2j\). The sequence of these three counts can be chosen independently of the specific realization of the edge data.

\textbf{Proof.} For a homogeneous vector \(z\) in the transverse space, avoiding all facet hyperplanes of \(K\), let \(\mathcal{J}\) consist of the facets of \(L\) whose inward homogeneous forms are positive at \(z\). Let \(J=|\mathcal{J}|\), and let \(H\) count ridges of \(L\) between \(\mathcal{J}\) and its complement. Initially take \(z\) in a sufficiently small open neighborhood of

\[
c+\epsilon t_1-\epsilon^2 t_2+\cdots+(-1)^{k-1}\epsilon^k t_k .
\tag{14}
\]

In section coordinates this inserts a new label just after \(c\) in alternating order. Indeed a determinant missing \(c\) has the sign at \(c\), and one containing \(c\) uses the first missing \(t_i\), whose coefficient sign cancels the \(i-1\) transpositions. For any basis \(c,l_1,\ldots,l_k\) with \(l_i\) increasing among the other labels, the coordinates of \(z\) have signs \(+,+,-,+,-,\ldots,+,-\). This is the ordered-minor replacement rule.

\textbf{Contact with one facet.} We need \(L_G(z)<L_i(z)\) for every other domain form through \(A\) missing \(B\). Compare consecutive cells of the fan from \(c\). If \(F\) avoiding \(c\) differs from \(F_*\), its first consecutive run has even length and has an unused label immediately after the run. Replace the first vertex of the run by that unused label. This gives another admissible \(F'\), and advances the first index. In the basis \(c,F\) the coefficient of the removed label is positive. Thus \(z\) is strictly on the \(c*F\) side of the common wall and the value of the domain form weakly decreases in passing to \(c*F'\). The inequality is strict unless both cells belong to the same merger. Iterating reaches the unmerged \(F_*\), with the last decrease strict. This proves the claim. It remains true upon subtracting any nonnegative combination of the basis vectors \(c,u_1,\ldots,u_k\) from \(z\), since \(L_G\) is maximal on each of them.

Insert, in the coordinates at \(A\),

\[
W=\delta(-z,-L_G(z))
\]

for sufficiently small \(\delta>0\). Among the facets through \(A\) missing \(B\) only \(G\) is touched, and all facets missing \(A\) are strictly satisfied. The strictly violated facets are the simplices \(A*B*F\) for \(F\in\mathcal{J}\). In the affine expansion in \(G\) the coefficients off \(A\) are the coordinates of \(z\) in the basis \(c,F_*\) multiplied by the factors \(-\delta/r_i\), and the coefficient at \(A\) tends to one. If \(r_0\) of the basis coefficients of \(z\) are positive and none is zero, the enlarged \(G\) has the indicated circuit type. Throughout our insertions \(1\le r_0\le p\) so both classes have at least two elements. All vertices of \(G\) survive and every other old vertex belongs to a facet missing \(A\). The new circuit relation is independent by its \(W\) coordinate.

Each new facet besides the enlarged \(G\) is the join of \(W\) and a ridge between a strictly violated and a strictly retained facet. Indeed a supporting plane through \(W\) must touch the old hull in dimension at least \(D-2\). At a ridge its normal is a positive combination of the two neighboring normals, so opposite strict slacks are necessary and sufficient. The ridges opposite \(A\) give \(J\) new simplices containing \(B\). Those containing \(AB\) give \(H\) further ones. Opposite \(B\) there are \(J-r_0\) additional simplices. To justify this subtraction, the boundary facets of \(c*F_*\) on \(L\) are obtained by deleting \(c\) or one of the odd \(u_i\). Deleting an odd label allows \(c\) to pair with \(t_m\) across the cyclic break, whereas deleting an even one leaves an odd initial run separated from \(c\). Only these boundary facets can have opposite neighbor \(G\). Their membership in \(\mathcal{J}\) is exactly positivity of the deleted coordinate. The even coordinates remain strictly negative. The enlarged \(G\) counts once in place of its predecessor. Subtracting the \(J\) lost facets proves (11).

\textbf{Reuse at the initial position.} For (14) the figure of the edge \(WB\) is obtained by adjoining \(z\) to \(L\) and making an arbitrarily small perturbation. Indeed in homogeneous coordinates \((y,s,\rho)\) the quotient map is

\[
(y,s,\rho)\longmapsto y+\frac{\delta(\rho-s)}{1+\delta L_G(z)}z .
\]

It kills \(W,B\), sends \(A\) to a positive multiple of \(z\), and changes the other projected columns by \(O(\delta)\). The section remains positive and all ordered signs persist. The old facets retained in \(L\) are exactly \(\mathcal{J}\). The new facets through the inserted label number \(H\). Thus \(J+H=U_k(n-2)\) and \(H=U_{k-1}(n-3)\) by counting facets through a vertex of the even dimensional cyclic polytope. Pascal\textquotesingle s identity gives (12).

Use the new order \(c'=A\), followed by \(c,t_m,t_{m-1},\ldots,t_1\), a reversal and cyclic shift preserving alternating type in even dimension. Facets through \(W\) missing \(B\) are the cones based on \(A*F\) for \(F\in\mathcal{J}\) except at the enlarged \(G\). Its projected circuit on \(c,F_*\) and \(A\) merges precisely the cells with the \(p\) positive coordinates omitted. These are one triangulation of that circuit by the alternating signs. They survive as the same merged domain by the quotient map. The merger uses \(c'\) and only the first \(k+1\) labels after it. This proves the required reuse.

To see the indexing in this change of edge, put
\(S=\{c,u_1,\ldots,u_k\}\). Before insertion the external faces of the simplex on \(S\) in the section are \(S\setminus\{i\}\) for \(i=c,u_1,u_3,\ldots,u_{k-1}\).
Indeed the terminal block pairs consecutively when \(c\) is deleted, and otherwise the cyclic pair at the break leaves two even runs precisely for odd indices.
After the initial insertion these are exactly the old facets on \(S\) that remain visible from the section interior. Coning them to the new first label \(A\) gives the cells absorbed in the enlarged facet. Every other retained old facet gives a separate cell. In the new order the labels of \(S\) are precisely the first \(k+1\) labels after \(A\).

\textbf{The variable position.} Starting at (14) subtract positive multiples, one at a time, of the following labels in order:

\[
x_0=c,\qquad x_j=t_{m-2j+1}\quad(1\le j\le p-2).
\tag{15}
\]

In each stage increase the multiple from zero until every facet form that can change sign has changed. Facet forms are inward, hence they never increase during the sweep. The set \(\mathcal{J}\) initially consists of all facets missing \(c\), together with those formed by \(c,t_m\) and \(a-1\) disjoint pairs in \(t_1,\ldots,t_{m-1}\). This follows either from (14) or by inserting a label between \(c\) and \(t_1\) in the evenness criterion.

In stage zero precisely the \(a\)-pair facets missing \(c\) leave. At the start of stage \(j\ge1\) the remaining facets have \(c\) and the last \(2j-1\) labels, followed in the description by \(a-j\) disjoint pairs chosen from the first \(m-2j+1\) labels. Those avoiding \(x_j\) leave during the stage. Those keeping it must also contain its predecessor, proving the description inductively. There are \(\binom{m-2j-(a-j)}{a-j}\) choices that leave, giving (13) also at \(j=0\). Each surviving facet contains all earlier pivots. For a changing facet \(F\) with inward form \(f_F\) the crossing parameter is thus \(f_F(z)/f_F(x_j)\), evaluated at the initial vector. These ratios can be made distinct by a generic rational choice in the open neighborhood of (14), since the normalized facet forms are distinct.

At a crossing for \(F\) the vector lies in the span of \(F\). Its expansion there has precisely \(a-j\) positive entries. For \(j=0\) this follows from the basis \(c,F\). For \(j>0\) use the basis \(F\cup\{x_j\}\), in the order starting with \(c\). Of the other \(k\) labels, \(x_j\) follows \(2(a-j)\) early labels, so its coefficient is positive. The earlier pivots, \(c\) and the preceding odd positions in the final block, have all been changed from positive to strictly negative. Their subtractions can be taken so large that these coordinates have turned negative in every later crossing basis containing them. These choices do not affect surviving facets. Removing the crossing coordinate leaves \(a-j\) positives and \(a+j\) negatives. The neighboring facet across deletion of a label has inward value with the sign of that coordinate. Thus \(H\) changes by \((a-j)-(a+j)=-2j\).

The pivot\textquotesingle s coordinate in \(c,F_*\) changes sign at the boundary facet obtained by deleting that pivot, one of the facets that leave in this stage. No other coordinate in that basis changes. After the last stage just one facet remains, its \(k\) neighbors are outside, and just the coordinate of \(u_1\) is positive. The distinguished event always occurs \textbf{last} in its stage, independently of the realization.

For the leaving facets write their free pairs in increasing order and replace the first label of their first run by the label following that run until the free pairs occupy the final available block. The fixed prefix and suffix are unchanged. Normalize each inward form to have value one at the pivot. Its value at the initial vector strictly increases under this replacement. Indeed the new form minus the old one vanishes on the common labels and the pivot, and is positive on the removed label. The coefficient of this first free label is positive, by (14). The final block is exactly the facet obtained by deleting \(x_j\) in \(c,F_*\). Thus the decrement reduced by one always occurs last. This also proves that the count sequence is independent of the chosen edge realization.

Equivalently, a leaving facet with \(u\) neighbors still in \(\mathcal J\) replaces \(k-u\) cut ridges by \(u\) cut ridges. Hence the signed change is \(2u-k\). The sign calculation gives \(u=a-j\). With \(J\) decreasing by one, the extra unit in the increment at the last crossing comes solely from the drop of \(r_0\).
 All selections can be made in rational open intervals between the crossings. \(\square\)

\section*{5 Keeping an arbitrary positive rank}\label{keeping-an-arbitrary-positive-rank}

The sweep gives more than Proposition 2. Set

\[
L_D(q)=
\begin{cases}
 B_D(D+3)-\eta_D,\qquad & q=2,\\
 B_D(D+4)-\eta_D+(q-3)(D-2),\qquad & q\ge3 .
\end{cases}
\]

\textbf{Theorem 5.} Let \(D\ge4\), \(q\ge2\) and \(1\le r\le q\). Every integer in

\[
\boxed{L_D(q)+p(q-r)\ \le y\le\ U_D(D+1+q)-pr}
\tag{16}
\]

is the facet count of a rational \(D\)-polytope on \(D+1+q\) vertices with exactly \(r\) exceptional facets, all independent circuits. In particular \(t(P)=1\) and \(t(P^\circ)=q+1-r\). Thus, fixing \(D\) and \(t(P^\circ)\), the left endpoint grows with slope \(D-2\) while the right endpoint is sharp.

Since \(B_D(D+1+q)\) increases by at least \(D-2\) per step, (16) gives (2) at \(r=q\). To see this increment, the difference of consecutive cyclic counts in dimension \(D-1\) is the cyclic count in dimension \(D-3\) with one fewer than the earlier vertex count, by Pascal\textquotesingle s identity, including the value two in dimension one.

\textbf{A local extension.} We will use two ways of appending one vertex in dimension \(D\). Suppose the polytope has two simplex facets \(F,G\) sharing a ridge. Inside the plane of \(G\) move just across this ridge, starting from a relative interior point of it. Explicitly take \((1+\epsilon)x-\epsilon v\) with \(x\) the ridge barycenter and \(v\) the opposite vertex of \(G\). Just \(F\) is strictly violated. This replaces \(F\) by \(D-1\) simplex facets and enlarges \(G\) to a circuit of type \((2,D-1)\), increasing the count by \(D-2\) and the rank by one. Alternatively an ordinary stacking beyond \(F\) increases the count by \(D-1\) without changing the rank. All earlier circuits persist. The following incidence count ensures that extensions can be iterated.

In fact if a simplex facet has no simplex neighbor then its \(D\) distinct neighboring facets are circuits. Each circuit has at most \(\lfloor(D+1)^2/4\rfloor\) ridges. Thus adjacency is certain if

\[
D(y-r)>r\lfloor(D+1)^2/4\rfloor .
\tag{17}
\]

Our examples in (16) satisfy \(y\ge D+1+(D-2)q\). At \(q=2\) this reduces to \(B_D(D+3)-\eta_D\ge3D-3\). In even dimension the left side is \(1+2\binom{p+2}3-(p-2)\), and in odd dimension it is \(1+\binom{p+3}3+\binom{p+2}3\). Both inequalities hold at \(p=2\) and persist by first differences. The bound continues by the increments of \(B_D\) and the definition of \(L_D\). Now \(D(D-3)\ge\lfloor(D+1)^2/4\rfloor\) for \(D\ge5\). In dimension four one may use two adjacent simplices at the edge \(WB\) after the sweep or the direct construction below.

\textbf{Dimension four in (17).} In the plane of the edge figure of \(AB\) a generic sign cut gives one nonempty chain on each side. In dimension four \(k=2\). In particular the \(J\) new facets on \(WB\) opposite \(A\) and the \(H\) new ones through \(WAB\) give consecutive simplex facets around the edge \(WB\). They survive any resolutions of other circuits. For the initial \(q=2\) construction of Section 2 that is needed for extension, \(y\ge9\) and \(r\le2\), so (17) holds. The local extensions themselves always produce adjacent simplex facets, since the new simplices share ridges. These observations suffice for all iterated extensions.

\textbf{Base and even sweep.} At \(q=2\) the two opposite pairs of Section 2 give (16) by resolving the first circuit into \(p+1\) simplices if \(r=1\). Now take \(D=2p\). For the step to \(q=3\), use the \(q=2\) seeds with offsets \(0\le h\le p-1\). For a step to any \(q\ge4\), use the \(q=3\) seeds with \(0\le h\le2p-4\) and perform initial insertions (12) up to excess \(q-1\). Throughout these initial insertions all earlier circuits survive and the offset \(h\) is unchanged. Each circuit is of type \((p+1,p)\). Apply Lemma 4 for the final insertion, then resolve \(q-r\) old circuits into \(p+1\) simplices each. The latter operation supplies the constant shift \(p(q-r)\). The final variable circuit stays intact.

For \(q\ge4\) the offsets have width \(2p-4\), and each step of the sweep changes the count by at most \(2p-3\). Hence all integers from

\[
M_D(n-1)+D-2-(2p-4)+p(q-r)
\tag{18}
\]

through \(M_D(n)+p(q-r)\) occur. If \(r\ge2\) the preceding excess at rank \(r-1\), followed by the local extension adding \(D-2\), joins this interval and reaches the desired lower endpoint by induction. For \(r=1\) the preceding excess at rank one followed by ordinary stacking gives a lower endpoint no larger than required, and its upper endpoint is \(M_D(n-1)+p(q-2)+D-1\). The difference of (18) from this upper endpoint is \(3-p\le1\).

At \(q=3\) use only stages \(0\le j\le l=\lfloor(p-1)/2\rfloor\). Their individual changes are at most \(p\), so the offsets \(0,\ldots,p-1\) suffice. The available continuous width from the top is

\[
p-1+\sum_{j=0}^l\left[(2j+1)\binom{p+1-j}2-1\right].
\]

Subtract \(\binom{p+3}p-1-3p+(p-2)\), the width required by (16). Expanding the difference in \(\binom{s-1}i\) for \(p=2s\) gives coefficients \(0,5,39,55,22\) in increasing \(i\), and for \(p=2s+1\) gives \(4,29,73,69,22\). These identities follow by summing cubics, or by the first five values since each branch has degree at most four. The differences are nonnegative. This proves the even case.

\section*{6 Lifting a sweep to odd dimension}\label{lifting-a-sweep-to-odd-dimension}

Take \(D=2p+1\) and \(q\ge3\). First use the even construction in dimension \(2p\) on \(n-1\) vertices with rank \(q\), before any resolutions. Call this polytope \(Q\), let \(f\) be its number of facets and let \(f_B\) count the ones through \(B\).

\subsection*{6.1 A lift with an exact counting rule}\label{a-lift-with-an-exact-counting-rule}

Lift the vertices \(v_i\) to homogeneous columns \((1,v_i,h_i)\) and add \(\omega=(0,0,1)\). Choose generic heights and add a common constant large enough for a positive affine chart. The old generators remain extreme by projection, and \(\omega\) is the only one with first coordinate zero. Facets through \(\omega\) correspond exactly to facets of \(Q\). Other facets are the full lower simplices of the lifting of \(Q\). The old circuit relations extend by the coefficient \(-\sum c_i h_i\) at \(\omega\) for an old relation \(c\). They remain independent. If the lower triangulation of an old circuit uses \(\tau\) simplices, the lifted circuit has parts \(\tau,2p+2-\tau\), by the sign rule of Section 1.

Take the height of \(B\) so negative that every full lower simplex contains \(B\). Indeed it suffices to be strictly below every affine height interpolant on a basis of the other points. The simplex opposite \(B\) in a full lower simplex lies on the boundary of \(Q\), since an internal neighbor would have to complete it with the same vertex. Conversely every maximal simplex on a facet missing \(B\) completes with \(B\). We obtain the count

\[
f^+=2f-f_B+\sum_{F\not\ni B}(\tau_F-1),
\tag{19}
\]

where the sum is over the exceptional facets missing \(B\). One may prescribe either sign independently on all those circuits before lowering \(B\). Their relations are independent on the remaining labels. Strict inequalities permit a final generic rational perturbation. For a circuit containing \(B\), the lower triangulation omits the class not containing \(B\), hence has size \(p\) when \(B\) is in the larger class of a \((p+1,p)\) circuit. This is the case in the seeds; subsequent insertions never add circuits containing \(B\).

\subsection*{6.2 The count through the sweep}\label{the-count-through-the-sweep}

First consider the initial position of the final insertion. The offset is \(0\le h\le H_*\), where \(H_*=p-1\) for \(q=3\) and \(H_*=2p-4\) thereafter. If \(w\) circuits miss \(B\), equations (8) and (12) give

\[
f=U_{2p}(n-1)-pq-h,\qquad
f_B=U_{2p-1}(n-2)-(p-1)(q-w).
\]

Use \(U_{2p+1}(n)=2U_{2p}(n-1)-U_{2p-1}(n-2)\). In (19) the deficit from \(U_{2p+1}(n)-pq\) is exactly \(2h\) plus the number of lifted circuits of type \((p,p+2)\). The others are balanced of type \((p+1,p+1)\). On resolving an unbalanced circuit into \(p+2\) simplices its contribution of one to the deficit disappears relative to the new rank bound. On resolving a balanced circuit into \(p+1\) simplices the deficit is unchanged. The fixed old circuits continue to behave in this way as the last insertion varies.

Indeed, for a circuit missing \(B\), the correction in (19) is \(p-1\) if its old lower size is \(p\), and \(p\) if that size is \(p+1\). For a circuit through \(B\), the correction instead enters through the subtraction of \(f_B\). If \(u\) of the \(w\) circuits missing \(B\) have lower size \(p\), substitution in (19) gives total deficit \(2h+(q-w)+u\). Thus each circuit through \(B\) and each of these \(u\) other circuits contributes exactly one unit. The choices of sign concern individual lifted realizations, not a single continuous lift over all crossings.

Retain one marked old circuit missing \(B\), always available from the seed. Its sign allows an offset of zero or one. If \(r\ge2\) retain the variable last circuit and \(r-2\) other old ones. For these other retained circuits take the unbalanced sign, which is already forced for those containing \(B\). Resolve all unwanted old circuits by the larger triangulation. For the last circuit take \(\tau=r_0+1\) in (19). At the initial position this makes it balanced. At each position the sweep-dependent increment in (19) is

\[
W=2J+H-r_0 ,
\tag{20}
\]

using (11). At the initial position the attained deficits from \(U_D(n)-pr\) include all \(2h+r-2,2h+r-1\). Over the entire sweep these consecutive offsets translate together. The increment \(W\) falls by \(2j+2\) at each step of stage \(j\), except for a fall of \(2j+1\) at the distinguished step. Its last value is \(2p-1=D-2\). Since \(2H_*+2\ge2p-2\) the offsets fill every gap.

The deficits \(0,\ldots,r-1\) at the initial position can also be obtained without prescribing \(B\) to be low. At \(h=0\) every \(p\)-set is cofacial in the even example because resolving all balanced-size choices into \(p+1\) simplices reaches the cyclic count and hence has all \(p\)-sets as faces by Section 1.1. Thus in the lift every \(p\)-set is cofacial through \(\omega\). Use arbitrary independent signs, with the required number of unbalanced circuits among those retained. Resolve the others as balanced circuits. To count, resolve the retained ones temporarily using the larger triangulations. All cofacial sets of size at most \(p\) survive, and the resulting simplicial polytope is neighborly. Each unbalanced circuit therefore costs one extra facet. This also proves attainment of the top by entirely balanced circuits at full rank.

For \(r=1\) keep only the marked circuit. Resolve the variable last circuit on its larger side, of size \(2p+1-r_0\). Relative to the shift \(p\) for a balanced resolution this adds \(p-r_0\). Consequently the increment, with the constant shift handled separately, is now

\[
W'=W+p-r_0 .
\]

The initial deficits are \(2h,2h+1\). The decrements are \(2j+2\) or \(2j\), and the terminal value is \(D-2+p-1\). Again all intermediate integers occur.

\subsection*{6.3 Joining the lower interval}\label{joining-the-lower-interval}

For \(r\ge2\) the attained interval starts at

\[
M_D(n-1)+p(q-r)+(D-2)-(2H_*+r-1).
\]

It therefore joins the interval obtained from the preceding excess at rank \(r-1\) by the local extension. For \(r=1\) the corresponding starting value is

\[
M_D(n-1)+p(q-1)+(D-2)+(p-1)-(2H_*+1).
\]

Its difference from the preceding rank-one upper endpoint after ordinary stacking is \(2p-3-2H_*\le1\). In both cases the lower endpoint at \(q=3\) supplied by the preceding excess is no greater than the one claimed, since \(B_D(D+4)-B_D(D+3)\ge D-2\). For the later steps the definition of \(L_D\) applies directly. This proves Theorem 5. \(\square\)

\section*{7 Completing the classification}\label{completing-the-classification}

\textbf{Proof of Theorem 1.} Only \(q\ge2\) remains. For use below, the lower endpoint in Theorem 5 satisfies \(L_D(q)\le B_D(n)-\eta_D\). The width in (16) is independent of \(r\) and at least

\[
\binom{p+q}p-1-pq+\eta_D\ge\binom p2\ge p-1 .
\]

The successive upper endpoints differ by \(p\). Their intervals therefore cover all integers from \(B_D(n)-\eta_D\) to \(U_D(n)-p\). Up through \(M_D(n)\) this coverage already holds at rank \(q\).

For the remaining top values consider first even dimension. Use a seed from (7) of excess two or three and, if necessary, the repeated initial insertion (12). Resolve every circuit into \(p+1\) simplices. The resulting deficits are \(0,\ldots,p-1\) using the seed of excess two if \(q=2\) and the seed of excess three if \(q\ge3\) and \(p\ge3\). At \(p=2,q\ge3\) the offset zero also gives deficit one by taking a single smaller resolution. In odd dimension lift the even seed and initial insertions of excess \(q\) using (19), and resolve every lifted circuit by the larger triangulation. This gives deficits \(2h\) by the same count as in Section 6, also for the seed \(q=2\) directly by (8). These include every even deficit less than \(p\). All these realizations are simplicial and hence indecomposable.

Finally use induction in \(D\) for the lower interval. In dimension three every \(4\le n\le y\le 2n-4\) is realized by a pyramid over a \((2n-y-1)\)-gon with \(y-n\) ordinary stackings on triangles. In dimension \(D\) a pyramid on a realization of \((n-1,y-1)\) in dimension \(D-1\) preserves \(q\) and realizes all \(n\le y\le B_D(n)\) except possibly when \(D=2p\) and \(B_D(n)-y\) is odd and strictly less than \(p-1\). These possible gaps lie within (2). Both the pyramid and its polar are indecomposable. This proves all assertions. \(\square\)

\textbf{Example.} In dimension eleven, the following ten pairs at the top of the small-excess ranges are

\[
\begin{aligned}
n=14\ &:\quad y=93,95,\\
n=15\ &:\quad y=199,201,203,205,\\
n=16\ &:\quad y=381,383,385,387.
\end{aligned}
\]

All admit simultaneous indecomposability. The small-excess restriction in Theorem 1 still matters. For example \(n=13\) in dimension eleven has only the counts specified by \(l+ab\).

\textbf{Further consequence.} For a fixed \(D\ge4\) and fixed \(t\ge1\), put \(r=q+1-t\). For all \(q\ge\max(3,t)\), (16) realizes a single continuous interval ending at the sharp bound with prescribed \(t(P^\circ)=t\). Its left endpoint is \((D-2)n+O_{D,t}(1)\). The proof uses real geometry only through strict inequalities, prescribed linear equalities and positive rescalings. It is also a rational construction algorithm; no claim about a polynomial bit bound follows from the qualitative perturbations.

\section*{Verification and provenance}
\begingroup\small
Lean checks the eight-vertex circuit calculation and the integer interval argument for overlapping rank bands. Python reconstructs the small deficit table and enumerates cofacets of sample rational Gale diagrams. It also checks both endpoint recurrences over a finite range. An additional program, \texttt{anc/sweep.py}, computes moment-curve walls and cut ridges directly over the rationals. The higher-dimensional perturbation and lifting arguments are not formalized.

This article revises part of an \href{https://github.com/jiaruiz077-cloud/F06-math-/blob/a6778b69da1f477ab410123d702851d3b148f510/12-Vertex-Facet-Pairs-and-Indecomposability-in-Every-Dimension.pdf}{earlier public preprint}. Generative AI contributed substantially to the mathematical arguments and writing. OpenAI Codex assisted with literature comparisons, revision, Lean proofs and finite checks. Some auxiliary proofs were adapted from a Gemini-assisted Lean development. No external peer review is claimed.\par\endgroup
\section*{References}
\begingroup\small
\begin{itemize}\tightlist
\item {[}U{]} J. Zhang, \href{https://github.com/jiaruiz077-cloud/F06-math-/blob/a6778b69da1f477ab410123d702851d3b148f510/10-Upper-Bounds-for-Polytopes-of-Prescribed-Deformation-Dimension.pdf}{Upper bounds for polytopes of prescribed deformation dimension}, for the rank estimate. The rank bound in Section 1.1 is also a consequence of \href{https://hexagonmath.org/abs/2701.00516v1}{Ordered face deficits for polytopes with intersecting facets}. We include the argument to fix the notation for the constructions. See also the earlier \href{https://github.com/jiaruiz077-cloud/F06-math-/blob/a6778b69da1f477ab410123d702851d3b148f510/11-Vertex-Facet-Spectra-and-Regular-Subdivisions.pdf}{Vertex--facet spectra and regular subdivisions} for the rank-two construction.
\item
  {[}P{]} G. Pineda-Villavicencio, \href{https://arxiv.org/abs/2612.35863}{Sharp vertex counts for counterexamples to Smilansky\textquotesingle s vertex--facet conjecture}, Theorem 1 and Section 2. At \(q=2\) its theorem already gives the polar indecomposability range strictly above \(B\) through \(M\).
\item
  {[}R{]} G. Reisner, \emph{Cohen--Macaulay quotients of polynomial rings}, Advances in Mathematics 21 (1976), 30--49. For parameters and the Hilbert series formula see also M. Larson, S. Payne and A. Stapledon, \href{https://doi.org/10.5802/alco.293}{Resolutions of local face modules}, Section 2.
\item
  {[}PP{]} A. Padrol and G. Poullot, \href{https://arxiv.org/abs/2512.05307}{The graph of implicit edge dependencies for indecomposability and beyond}, Section 3.3.2. Z. Smilansky, \emph{Decomposability of polytopes and polyhedra}, Geometriae Dedicata 24 (1987), 29--49, Conjecture 6.12.
\item
  {[}SZ{]} H. Sjöberg and G. M. Ziegler, \href{https://arxiv.org/abs/1803.04801}{Characterizing face and flag vector pairs for polytopes}, Section 3. Classical background on the projection problem and the parity obstruction.
\item
  P. McMullen, \emph{The maximum numbers of faces of a convex polytope}, Mathematika 17 (1970), 179--184. For the halfspace criterion and cyclic order see also G. M. Ziegler, \emph{Lectures on Polytopes}, Chapters 0 and 6.
\item
  Lagrange\textquotesingle s four-square theorem and Gauss\textquotesingle s three-triangular-number theorem are used only in Section 2, to join explicit rank-two counts to a fixed universal range.
\end{itemize}
\endgroup
\end{document}